\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Parallelepipeds Uniquely Maximize the Isotropic Constant Among Zonotopes with Up to Two Extra Generators},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\seg}[1]{[#1]}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\spanlin}{span}

\title[Parallelepipeds Maximize $L_K$ for $n+2$ Generators]{Parallelepipeds Uniquely Maximize the Isotropic Constant Among Zonotopes with Up to Two Extra Generators}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25687099}{December 27, 2026, 13:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JXWRK.BWFMS}{mathpreprints.org/JXWRK.BWFMS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Among $n$-dimensional zonotopes with at most $n+2$ generators, the only
local maximizers of the isotropic constant in the generator variables
are parallelepipeds. We extend the reduction for $n+1$ generators
by moving two generators together. Each step translates parallel
chords and both endpoints simplify the configuration. At most
$4^{n-1}$ maps to the unit cube suffice to express every normalized
signed determinant of points in the zonotope as a weighted average
of their image determinants, with the same maps and weights for all
tuples. This gives a transport bound in terms of the isotropic
constant. We also obtain sharp comparisons with the cube for random
linear images, their polars about the Santal\'o point, and centroid
bodies. The reduction extends to sums of zonotopes joined along
lines in a tree, with arbitrarily many directions in planar pieces.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JXWRK.BWFMS}{mathpreprints.org/JXWRK.BWFMS} and \href{https://github.com/david44hello/paper_zonotopes_two_extra_generators_slicing/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 13:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25687099}{doi:10.5281/zenodo.25687099} (latest \href{https://doi.org/10.5281/zenodo.25687098}{25687098}) \textperiodcentered{} \href{https://github.com/david44hello/paper_zonotopes_two_extra_generators_slicing/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_zonotopes_two_extra_generators_slicing/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\begin{itemize}
\item We prove the sharp symmetric slicing bound for every
$n$-dimensional linear image of an $(n+2)$-dimensional cube.
Kipp \cite[Proposition 6.1]{Kipp} proved the bound and equality case with one extra generator.
\item A finite tree of parallel chord movements gives a pointwise
identity for signed determinants and a quantitative coupling with the cube.
\item The cube maximizes normalized random image volumes in increasing
convex order in this class. The same assertion holds for reciprocal
polar volumes. We characterize equality for strictly increasing convex tests
of each volume separately and for the
corresponding $L_p$ centroid comparisons for $1\le p<\infty$.
\end{itemize}

Write $\seg u=[-u,u]$ and take all zonotopes centered at the origin.
A generator $u$ denotes the summand $\seg u$ in a Minkowski sum.
Write $[x_1,\ldots,x_n]$ for the $n\times n$ matrix with columns $x_1,\ldots,x_n$, $|K|$ for volume in the ambient dimension $n\ge1$, $|x|$ for the Euclidean norm of a vector $x\in\R^n$, and $U_K$ for
uniform probability on a convex body $K$. Put
\[
 Q=[-1/2,1/2]^n,\qquad
 L_K=\frac{(\det\Cov U_K)^{1/(2n)}}{|K|^{1/n}},\qquad
 G(K)=2n\log(L_Q/L_K),\qquad L_Q=1/\sqrt{12}.
\]
Here $G$ is the deficit in the conjectured bound $L_K\le L_Q$ for
all origin-symmetric convex bodies \cite[Conjecture 1]{FMS}.
For the uniform law it equals twice the differential entropy minus
$\log\det\Cov U_K$ and minus $n\log 12$. All these comparisons are invariant under
invertible linear changes of coordinates.

\begin{theorem}\label{th:main}
Let $K=\sum_{i=1}^m\seg{u_i}$ with spanning generators in $\R^n$
and $m\le n+2$. Then $L_K\le1/\sqrt{12}$, with equality precisely
for parallelepipeds. For fixed $m$, these are also the only local
maximizers among spanning lists in $(\R^n)^m$.

There are $M\le4^{n-1}$ odd bi-Lipschitz piecewise affine homeomorphisms
$T_j:K\to Q$ carrying $U_K$ to $U_Q$, with positive weights $\pi_j$
summing to one, such that for all $x_1,\ldots,x_n\in K$,
\begin{equation}\label{eq:tuple}
 \frac{\det[x_1,\ldots,x_n]}{|K|}
 =\sum_{j=1}^M\pi_j\det[T_j x_1,\ldots,T_j x_n].
\end{equation}
Each linear part on a full-dimensional piece has determinant $1/|K|$.
\end{theorem}

\begin{corollary}\label{cor:transport}
If also $X\sim U_K$ has identity covariance, some $j$ and orthogonal
$O$ give $Y=\sqrt{12}\,O T_j X$ with
\[
 \det \E[XY^\top]\ge e^{-G(K)/2},\qquad
 \E|X-Y|^2\le 2n(1-e^{-G(K)/(2n)})\le G(K).
\]
Thus the same upper bound holds for the squared quadratic Wasserstein
distance to a suitably oriented isotropic cube.
\end{corollary}

The key step is to vary an independent pair $u,v$ by the same multiple
of $u-v$. Suitable signs on the facets of the remaining sum make this a
parallel chord movement. Furthermore, the finite reduction can keep one
distinguished line in an arbitrary origin-symmetric base polytope. This yields the
tree extension in Section~\ref{sec:tree}. Sections~\ref{sec:random}
and~\ref{sec:centroid} give the other comparisons.

\paragraph{Related work.}
Rogers and Shephard \cite{RS} proved the volume convexity used
in the method of shadow systems. Campi, Colesanti and Gronchi \cite{CCG}
used parallel chord movements for random polytopes. Meckes
\cite[Proposition 2.7 and Theorem 2.9]{Meckes} treated symmetric
sample hulls and planar maxima. In particular, nonlinear movements
exclude local maximizers of the isotropic constant when they stay
in the comparison class. Kipp \cite[Lemma 6.3 and Proposition 6.1]{Kipp}
varies a single extra generator of a box, reaching a box by iteration,
and observes immediately after the proof of Proposition~6.1 that the
first motion already rules out non-parallelepiped local maximizers
among zonotopes with $n+1$ generators.
His cubical-zone theorem concerns local maximization among all symmetric
bodies. Here the deformations stay in the space of the given number
of generators. Unlike Kipp's reduction for one extra generator, whose
endpoints are affinely equivalent, our paired reduction uses both
endpoints at each step even when they are inequivalent.
In an earlier companion paper \cite[Theorem 7.2]{Lines}, we proved
the sharp slicing bound and its equality case for Minkowski sums along
trees of planes, even with arbitrary origin-symmetric planar convex
summands, by a different line-sum argument; the present reduction
is independent of that method and adds simultaneous determinant maps,
higher-dimensional tree attachments, transport bounds, and random image
and centroid comparisons.
The present reduction does not address three extra generators or the
unrestricted zonoid inequality.

\section{Moving a pair of generators}\label{sec:slide}

A parallel chord movement displaces each point by $t$ times a vector
parallel to a fixed direction, constant along lines in that direction.
The resulting set must remain convex for the whole parameter interval.
We use intervals $[t_-,t_+]$ with $t_-<0<t_+$ and call the movements
below slides. Our slides have odd, continuous piecewise affine scalar
speed. It vanishes near the origin and is nonzero on an open subset
of the interior. These properties persist when one takes a product
with a fixed symmetric polytope or conjugates the maps by an invertible
linear map.

\begin{lemma}\label{lem:slide}
For independent $u,v$ put $a=(u+v)/2$, $d=u-v$. Let $V$ be an
origin-symmetric polytope in $\R^n$ satisfying one of the following
dimension conditions, and form the indicated list of linear functionals.
\begin{enumerate}
\item If $V$ has interior, take its facet normals as linear functionals,
omitting those with $f(d)=0$.
\item If $V$ spans a hyperplane transverse to $d$, take just one
nonzero functional with that kernel.
\end{enumerate}
In either case suppose $f(u)f(v)<0$ throughout the list. Then
\[
 Z_t=V+\seg{u+td}+\seg{v+td},\qquad
 t\in [t_-,t_+]=\bigcap_f\{t:|f(a+td)|\le |f(d)|/2\}
\]
is a slide. The volume is constant and $L_{Z_t}^{2n}$ is a strictly
convex quadratic in $t$. At either endpoint at least one listed functional
vanishes on exactly one of the moved vectors.
\end{lemma}

\begin{proof}
The list is nonempty by boundedness in the first case. Each interval
is bounded and contains zero in its interior since
$f(u)f(v)=f(a)^2-f(d)^2/4$. The pair transformation
$(u,v)\mapsto(u+td,v+td)$ has determinant $1$, so the two moved
generators remain independent. Saturation gives the last assertion,
as the difference of the vectors stays equal to $d$.

Use linear coordinates $x=y+zd$ with $a$ horizontal. Let $B$ be the
horizontal projection of $V$ and $[l(y),h(y)]$ its fibers. The base
$B$ has interior in the horizontal space even in the hyperplane case,
where the two graphs coincide. On $B$, $h$ is a minimum and $l$ a
maximum of affine functions coming from the listed constraints.
Omitted facets constrain the projection alone. The two moving
segments sum to
\[
 \{sa+(ts+r)d: |s|\le 2,\ |r|\le1-|s|/2\},
\]
by taking $s$ to be the sum of their parameters in $[-1,1]$ and $r$
half the difference. For $y\in B+[-2a,2a]$, let $\beta(y)$ be the
point nearest zero in the nonempty closed interval
\[
 I(y)=\{s\in[-2,2]: y-sa\in B\}.
\]
The top and bottom of $Z_t$ above $y$ are respectively
\[
 \max_{s\in I(y)}(h(y-sa)+ts+1-|s|/2),\qquad
 \min_{s\in I(y)}(l(y-sa)+ts-1+|s|/2).
\]
In each expression the first two terms together are $1/2$-Lipschitz
in $s$, as the affine slopes are $f(a)/f(d)+t$.
Since $|s|-|\beta(y)|=|s-\beta(y)|$ on $I(y)$, both optima occur
at $\beta(y)$, including possible ties at the endpoints. Thus the map
\begin{equation}\label{eq:map}
 S_t(y,z)=(y,z+t\beta(y))
\end{equation}
takes $Z_0$ onto $Z_t$. It preserves volume by Fubini, and its inverse
subtracts the shift. The bounds defining $B$ make the lower and upper
endpoints of $I(y)$ a finite maximum and minimum of affine functions
on the entire enlarged base. Taking the nearest point to zero preserves
continuity and piecewise affinity. The speed is odd by symmetry.
It vanishes on $B$ and is nonzero off $B$, and both regions have
interior since $a\ne0$ and $B$ is bounded.

For a uniform point $(Y,W)$ of $Z_0$ in these coordinates the covariance
determinant after the slide is
\[
 \det\Cov(Y)\ \inf_{b\in\R^{n-1}}\E(W+t\beta(Y)-b\cdot Y)^2 .
\]
This is the Schur complement formula, using centering. After orthogonal
projection off the span of the coordinates of $Y$ in $L^2$, the squared
norm has positive quadratic coefficient. Indeed $\beta(Y)$ cannot be
linear in $Y$ almost surely by the two open regions and positivity of
fiber length in the interior. The volume is fixed, proving the claim.
\end{proof}

\section{Reduction with a distinguished line}\label{sec:tree}

At each step keep both endpoint bodies as children in a binary tree.
We count slides along a branch. Between steps we may discard zero
generators, combine parallel ones and describe independent factors as
a product. These are descriptions of the same set. All maps are taken
back to the original space, so every node has the original volume.

\begin{proposition}\label{prop:attach}
Let $P=-P$ be a polytope spanning $W$, and let $U$ have dimension
$p+1$ with $U\cap W=\R e$ for some $e\ne0$. Start with
\[
 P+\sum_i\seg{v_i},\qquad v_i\in U,\qquad
 \spanlin(e,v_1,v_2,\ldots)=U
\]
in $W+U$, with a finite list of vectors. Count the distinct directions
outside $\R e$, say $m$. If $m\le p+2$, every branch of a suitable tree
ends within $2p$ slides at a linear image of
\[
 (P+\seg{\lambda e})\times[-1,1]^p
\]
for some $\lambda\ge0$ depending on the branch.
For $p=1$ one may take any $m$ and use at most $m-1$ slides.
\end{proposition}

\begin{proof}
Absorb segments on the line into $P$, and merge parallels.
The case $p=0$ is immediate. For $p=1$ a single remaining direction
splits off as an interval. With two, orient the two generators oppositely
across $W$ and use the hyperplane case of Lemma~\ref{lem:slide}.
At either endpoint one vector enters $\R e$ and the other splits off.

With at least three, express the directions outside the line as
$g+s_i e$ with fixed $g\in U\setminus\R e$. Pick consecutive parameters,
orienting the first generator along its displayed direction and the
second against its direction. For the remaining sum $V$, any facet
functional restricts to $U$ as zero or with kernel $\R e$ or an
unchosen direction. Indeed, if it kills no remaining generator in
$U\setminus\R e$, its exposed face is a translate of a face of $P$,
which must have dimension $\dim W$. Thus it kills $W$. Each nonzero
restriction takes opposite signs on the pair. Lemma~\ref{lem:slide}
applies, and at each endpoint a moved generator joins the line or
another existing direction. The number $m$ decreases. This proves
the planar assertion.

Proceed by induction on $p\ge2$. Choose $p$ generators independent
modulo $W$ and denote them by $e_1,\ldots,e_p$. They span a complement
$H$ to $\R e$ in $U$. Use the basis $e_0=e,e_1,\ldots,e_p$ in $U$.
Write $u,v$ for the at most two extra generators, padding by zeros.

\emph{An ordinary coordinate vanishes.}
If $u_j=v_j=0$ for some $j>0$, split off $\seg{e_j}$ and use induction.
If $u_j=0\ne v_j$, orient $e_j,v$ oppositely across the hyperplane
spanned by $W$ and the other ordinary basis vectors. These two
generators are independent after merging parallels. The remaining sum
spans that hyperplane. At either endpoint of the hyperplane slide one
vector enters it and the other splits off. At most $(p-1)+2$ directions
remain outside $\R e$, including the other basis vectors. This costs
at most $1+2(p-1)$ slides in total. Interchange $u,v$ if needed.
This also covers all lists with fewer than two extras.

\emph{The distinguished coordinate vanishes.}
Suppose $u_0=0$. If $v_0=0$ too, the sum is a product of $P$ with a
zonotope in $H$ having at most $p+2$ generators. In that factor take
one generator as a one-dimensional base and its line as the distinguished
line. The induction hypothesis with $p-1$ new dimensions applies since
at most $p+1$ directions remain.

Otherwise write $v=h+\alpha e$ with $0\ne h\in H$ and $\alpha\ne0$.
Use the new base $P+\seg v$ in $W'=W+\R v$. The remaining $p+1$
generators lie in $H$, span $H$, and $H\cap W'=\R h$. By induction
we are left, apart from $p-1$ intervals, with
\[
 P+\seg v+\seg{\gamma h},\qquad \gamma\ge0.
\]
If $\gamma=0$ we are done. Otherwise $v,\gamma h$ are independent and
transverse to $W$ in $W'$. One hyperplane slide over $P$ leaves an
interval and a segment in $W\cap\spanlin(v,h)=\R e$. Again at most
$1+2(p-1)$ slides suffice.

\emph{No coordinate vanishes.}
Put $r_j=u_j/v_j$ for $0\le j\le p$. If two ratios coincide, choose a
nonzero index $i$ of that pair and exchange $e_i$ with $v$ in the basis.
The new extras have coordinates
\[
\begin{array}{c|cc}
 &u&e_i\\ \hline
 v&r_i&1/v_i\\
 e_j\ (j\ne i)&v_j(r_j-r_i)&-v_j/v_i .
\end{array}
\]
At the other index we are in one of the zero cases above.

For distinct ratios, if all signs agree, orient the extra vectors
directly to have negative coordinate products. Otherwise one of the
negative minimum and the positive maximum occurs at an ordinary index.
Reverse $u$ if needed to put the negative minimum at such an $i$.
Use the same exchange. All row products then have sign
$-\operatorname{sign}(v_i)$, so reorient one extra vector if needed.
In every case the distinguished basis vector $e$ is unchanged.

Now $V$ is the product of $P$ and the box on the current ordinary basis.
A box facet tests an ordinary coordinate. A facet from $P$ tests a
multiple of coordinate zero on $U$, possibly the zero multiple.
Lemma~\ref{lem:slide} applies. At either endpoint a coordinate of
exactly one moved vector vanishes. After merging or absorbing any
redundant directions, one of the preceding cases applies. The total
cost is at most $1+(1+2(p-1))=2p$.
\end{proof}

For a spanning list of at most $n+2$ generators, take any nonzero
generator as the initial base segment. The proposition with $p=n-1$
gives a tree of depth at most $2(n-1)$ ending at parallelepipeds.

\begin{corollary}\label{cor:trees}
The same reduction applies to the following sums. Start with a finite rooted
tree of vector spaces. Attach each child along a line in the parent,
taking its other dimensions in direct sum with all preceding spaces.
Place a spanning zonotope in each space and take the Minkowski sum.
In counting directions at a vertex include the lines to its children.
At the root of dimension $d$ allow at most $d+2$ directions. At each
other vertex of dimension $d$ allow at most $d+1$ directions outside
the line to its parent. The depth bound $2(n-1)$ holds in the total
dimension $n$. One may drop the count at any planar vertex if one
only requires a finite tree of slides. Products and invertible linear
images are also allowed.
\end{corollary}
\begin{proof}
Remove leaves first. Apply Proposition~\ref{prop:attach} with the
remaining sum as base. Its span meets the leaf space in the specified
line. The segment returned to the parent is already accounted for in
the count. Keep the interval factors separate. Finish at the root as
above, using any one of its generators as base. The sum of $d-1$ over
the vertices is $n-1$. For a planar vertex exempt from the count, with $m$ directions
outside the distinguished line after collecting child segments,
use $m-1$ in place of the contribution $2$ to the depth. For products
add the depths of the factors.
\end{proof}

For example, for $n\ge2$ take a tree on the coordinate axes of $\R^n$ and add arbitrary
origin-symmetric convex polygons in the coordinate planes of its edges.
These polygons are zonotopes, as one sees by matching opposite edges
and summing the corresponding centered segments of the same lengths.
Adjoin the edge planes successively, each meeting the previous span in
one coordinate line. The slicing bound and its equality case for sums on trees of
planes, even with general origin-symmetric planar convex summands, were obtained by
a different line-sum argument in \cite[Theorem 7.2]{Lines}.

\section{One family of maps for all determinants}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use the reduction above. At each node take the two children with
positive probabilities such that the mean of the parameter is zero.
This choice depends on the node alone. Every leaf is a centered
parallelepiped, hence has $L=L_Q$. Strict convexity in
Lemma~\ref{lem:slide} shows by backward induction that every nonterminal
node has $L<L_Q$. In particular only parallelepipeds can attain
equality, and these do attain it by linear invariance.

If the starting body is not a parallelepiped, a first slide occurs.
It gives a strict improvement in $L$ arbitrarily close to the starting
parameter on at least one side. Before this slide the operations have
only combined parallel segments, split off independent factors, or
changed the linear description. A change to a merged vector lifts to
changes in the original vectors in their fixed signed proportions.
Keep the zero generators fixed. Thus the improvement holds in the
original space of spanning lists.

Apply the random choice of child simultaneously to any tuple in $K$.
At a given node its column matrix changes by $t d b^\top$ with $b$
the vector of speeds at the current points. Its determinant is affine
in $t$ by multilinearity, so its conditional mean is unchanged.
Iterate and send each leaf linearly onto $Q$ with positive orientation,
using a reflection of $Q$ if necessary. These final maps all have
determinant $1/|K|$. The compositions $T_j$ along the branches and
their path probabilities give \eqref{eq:tuple}. The depth bound gives
$M\le 2^{2(n-1)}$. Formula \eqref{eq:map} and its inverse on each
step give all the claimed regularity and transport properties.
\end{proof}

The argument for the bound, its rigidity, and \eqref{eq:tuple} works
for every finite reduction above. With depth $D$ use $M\le 2^D$.
Hereafter $K$ denotes any zonotope covered by Theorem~\ref{th:main}
or Corollary~\ref{cor:trees}, including the planar exceptions.

\begin{proof}[Proof of Corollary~\ref{cor:transport}]
In fact for any random $X$ in $K$ and any integrable random vector
$F\in\R^n$ on the same probability space,
\begin{equation}\label{eq:cross}
 \sum_j\pi_j\det \E[F(T_j X)^\top]
       = |K|^{-1}\det \E[FX^\top].
\end{equation}
Take $n$ independent copies of the pair. Multiply \eqref{eq:tuple}
by $\det[F_1,\ldots,F_n]$ and integrate. Expanding both determinants
gives $n!$ times the corresponding cross determinant on each side.

Now take $X$ isotropic uniform and $F=X$. After scaling the image by
$\sqrt{12}$, some summand's cross determinant is at least
$12^{n/2}/|K|=e^{-G(K)/2}$. By polar decomposition the orthogonal
map $O$ can make this cross matrix positive definite without changing
its determinant. Its eigenvalues lie in $(0,1]$ by Cauchy--Schwarz
since both covariances are the identity. The arithmetic-geometric
mean inequality yields $\operatorname{tr}\E[XY^\top]\ge
n e^{-G(K)/(2n)}$. Expand the squared distance and use
$1-e^{-s}\le s$.
\end{proof}

For an $n\times N$ matrix $X$ with $N\ge n$ write $\Delta(X)$ for the
vector of signed maximal minors in increasing column order. Let
$J$ have the path probabilities $\pi_j$ independently of $X$, whose
columns belong to $K$, and put $Y_i=T_J X_i$. Then
\begin{equation}\label{eq:conditional}
 \E[\Delta(Y)\mid X]=\Delta(X)/|K|.
\end{equation}
This holds with arbitrary dependence between the columns. Fixed linear
combinations of columns are allowed on both sides by Cauchy--Binet.
In particular the identity includes signed affine simplex volumes
by taking differences.

For independent uniform columns of $X$, the columns of $Y$ are
independent uniform points of $Q$, even conditionally on $J$.
Consequently \eqref{eq:conditional} compares the normalized minor
vectors in convex order. For the first $n$ columns let $D_K,D_Q$
be the corresponding entries of $\Delta(X)/|K|,\Delta(Y)$. Then
\begin{equation}\label{eq:error}
 \E(D_Q-D_K)^2=\E D_Q^2-\E D_K^2
 =\frac{n!}{12^n}\left(1-12^n L_K^{2n}\right),
\end{equation}
by the same determinant expansion as in \eqref{eq:cross}. For a
non-parallelepiped this is positive. Hence conditional Jensen is
strict in expectation for every finite strictly convex test on the
whole vector space of minors.

\section{Random linear images and polar volumes}\label{sec:random}

For a compact convex $D\subset\R^n$ with interior write $D^*$ for
the polar of $D$ after translation of its Santal\'o point to zero.
Thus $|D^*|=\min_{z\in\operatorname{int}D}|(D-z)^\circ|$,
where $A^\circ=\{u:\sup_{x\in A}u\cdot x\le1\}$. Put
$R(D)=1/|D^*|$, extended by zero if $D$ has no interior.
For an $n\times N$ matrix $X$ of independent $U_K$ columns and a
compact convex set $C\subset\R^N$ of affine dimension at least $n$,
put
\[
 V_C(K)=|XC|/|K|,\qquad W_C(K)=R(XC)/|K|.
\]
Taking the simplex with vertices $e_1,\ldots,e_N$ for $N\ge n+1$
gives the ordinary sample hull. The crosspolytope and $[-1,1]^N$
give the symmetric sample hull and the sum of the centered segments.

\begin{theorem}\label{th:random}
Let $K\subset\R^n$ be any zonotope covered by Theorem~\ref{th:main}
or Corollary~\ref{cor:trees}, including the planar exceptions.
For any finite list of such sets $C$, using the same matrix $X$ throughout,
form the vector $A(K)$ of their $V_C(K)$ and $W_C(K)$. Then
\[
 \E\Phi\big(\Delta(X)/|K|,A(K)\big)
 \le \E\Phi\big(\Delta(Y),A(Q)\big),
\]
where $Y$ has independent $U_Q$ columns, $A(Q)$ uses $Y$, and $\Phi$
is any finite continuous convex function on the product of the minor
space and the nonnegative orthant, nondecreasing in each volume
coordinate. For a strictly increasing convex test of any single
$V_C$ or $W_C$, equality holds exactly for parallelepipeds.
\end{theorem}

Paouris and Pivovarov \cite[Corollary 4.2 and Theorem 5.1]{PP}
establish Steiner convexity for the random image model and stochastic
comparison with a ball on the minimizing side. Rebollo Bueno
\cite[Theorems 3.4, 3.6 and Lemma 4.1]{RB} uses reciprocal polar
volumes in the planar extremal problem, including symmetric images
and the Santal\'o polar of ordinary hulls. Our upper comparison is
in increasing convex order. It makes no assertion of ordering all
tail probabilities.

\begin{proof}
At a slide hold the sample fixed and apply \eqref{eq:map} to each
column. The image of $C$ has the form $D_t=(X+t d b^\top)C$.
It has fixed horizontal projection. Above each projected point
the feasible coefficient vectors in $C$ form a fixed compact convex
set. The length of the fiber is the maximum minus the minimum over
that set of a coordinate affine in $t$. Thus $|D_t|$ is convex by
integration, also for a projection of measure zero.

By Meyer and Reisner \cite[Theorem 1]{MR}, $R$ is convex along
nondegenerate shadow systems, that is, moving convex hulls of bounded
point sets with bounded speeds parallel to a fixed vector and interior
at all times. We detail the extension here. First, $R$ is continuous
in the Hausdorff metric. At a full-dimensional limit squeeze between
inner and outer dilations about an interior point with ratios tending
to one. This works by support function convergence, inclusion
monotonicity of $R$ from the minimum formula, and homogeneity of degree
$n$. At a lower-dimensional limit the approximants are bounded and
in slabs of widths tending to zero. The polar about any interior
point contains a fixed ball and a segment of length at least the
reciprocal of the slab width, so its volume tends uniformly to infinity.

Thicken $D_t$ by a fixed ball of radius $\epsilon>0$. The resulting
system is indexed by a compact set of starting point and speed pairs,
using the coefficients in $C$ and points of the ball. To allow for
coincident starting points with different speeds, use finite nets of
these pairs and perturb their starting points by at most the mesh to
make them distinct. Their moving convex hulls converge in Hausdorff
distance uniformly on the bounded parameter interval. Since every
thickened member contains a ball of radius $\epsilon$, sufficiently
close approximants have interior throughout, by support function
comparison. Apply \cite[Theorem 1]{MR} to them. Pass first to the
thickened system and then to $D_t$ by continuity.

Both $|D|$ and $R(D)$ scale by the absolute determinant under invertible
linear maps. Thus for the same random branch as in
\eqref{eq:conditional}, the conditional mean of each terminal volume
coordinate given $X$ dominates the starting coordinate. Apply
monotonicity and Jensen. All arguments stay bounded.

For strictness at a non-parallelepiped, use the first slide. Choose
$n$ coordinate functionals independent on $\spanlin(C-C)$, so that
the coordinate projection from $\spanlin(C-C)$ onto those $n$
coordinates is surjective.
Set one corresponding column at an interior point $(y,z)$ with
$\beta(y)\ne0$. Since $y\ne0$, it lies on some linear graph over the
horizontal space. Set the other $n-1$ selected columns on that graph
near zero with horizontal components a basis, so their speeds vanish.
Set all remaining columns to zero. The initial image has rank at most
$n-1$. At either endpoint the selected columns become independent,
so the image of $\spanlin(C-C)$ has rank $n$. Thus both functionals
are zero initially and positive at both endpoints. By continuity
both endpoint values exceed the starting value on an open product
of interior neighborhoods of positive sampling probability. Strict
increase of the scalar test gives a strict comparison at this step.
A parallelepiped gives equality by a linear change of coordinates
of positive determinant.
\end{proof}

\section{Centroid bodies}\label{sec:centroid}

Let $E$ be a rearrangement-invariant Banach function space on the unit
interval. Use its norm on bounded random variables on a nonatomic
probability space by taking the decreasing rearrangement of the
absolute value. In particular this defines the same norm on uniform
probability spaces of convex bodies, via measure space isomorphisms
modulo null sets. As in \cite[(47)--(48)]{Gardner}, define
\[
 h_{\Gamma_E K}(u)=\|u\cdot X\|_E,\qquad X\sim U_K .
\]
This norm on $\R^n$ is the support function of a symmetric convex
body, and $\Gamma_E(AK)=A\Gamma_E K$ for invertible linear $A$.
Write $\Gamma_p$ for $E=L_p$.

\begin{theorem}\label{th:cent}
Let $K\subset\R^n$ be any zonotope covered by Theorem~\ref{th:main}
or Corollary~\ref{cor:trees}, including the planar exceptions. Then
\begin{equation}\label{eq:cent}
 \frac{|\Gamma_E K|}{|K|}\le\frac{|\Gamma_E Q|}{|Q|},
 \qquad
 |K|\,|(\Gamma_E K)^\circ|\ge |Q|\,|(\Gamma_E Q)^\circ|.
\end{equation}
If the restriction of the norm to bounded functions is strictly
convex, or $E=L_1$, equality in either inequality is equivalent to
$K$ being a parallelepiped. In particular this holds for all
$1\le p<\infty$. For $L_\infty$ the first inequality is always
an equality.
\end{theorem}

Campi and Gronchi \cite{CG,CGrev,CGpolar} developed these shadow
system methods for $L_p$ centroid bodies and their polars, including
reverse inequalities in the plane and the volume-product inequalities
of \cite[Theorems 1 and 2]{CGpolar} on the polar side. Gardner
\cite[(47)--(49), Lemma 5.1, Propositions 5.3 and 5.6, and Remark 5.7(ii)]{Gardner}
gave the function space formulation, the lifted-body construction, and
the strict convexity argument for direct volumes. We give a direct
supporting-majorant proof for these slides on the direct side and
prove the polar comparison with its strictness, including $L_1$, by
successive one-dimensional triangular substitutions. For $E=L_\infty$,
the direct ratio is identically one, while the polar inequality
specializes to the classical zonoid volume-product theorem of Reisner
\cite{Reisner} (with a proof and rigidity by Gordon, Meyer and Reisner
\cite{GMR}; see also \cite{CGpolar}).

\begin{proof}
We need only prove convexity of the direct volume and the reciprocal
polar volume along each slide, with strictness as asserted.
The volume of the moving body itself is constant. Hence, just as for
the isotropic constant, the result follows by backward induction
from the leaves and linear invariance of the two ratios.

\emph{Direct volumes.}
Use the coordinates of \eqref{eq:map}, write $(Y,W)$ for the initial
uniform point and let $m=n-1$. Following Gardner
\cite[(47)--(49), Lemma 5.1 and Proposition 5.3]{Gardner}, form
the body $D$ in $\R^{m+2}$ with support function
\[
 h_D(u,a,b)=\|u\cdot Y+aW+b\beta(Y)\|_E .
\]
It has interior. A vanishing linear combination must have $a=0$ by
variation along the chords, then $u=0$ by the open zero region and
$b=0$ by the nonzero region. The image of $D$ by
$(y,w,s)\mapsto (y,w+ts)$ is precisely the centroid body at time
$t$ by the support functions. Its volume is convex by integration
of fiber lengths as in Section~\ref{sec:random}.

For a strictly convex norm on bounded functions, $h_D$ is a strictly
convex norm. Thus no point of $D$ maximizes two nonproportional
linear forms, by strict triangle inequality. Over any interior
horizontal point $y$ of the projection of $D$, two different times
cannot have a common maximizer of $w+ts$ on that fiber. Indeed,
the maximum as a function of $y$ is concave and has a supporting
affine majorant touching there. Subtracting its linear part gives
a global supporting functional of $D$ with last coordinates $(1,t)$.
A common maximizer would contradict the preceding observation.
Hence the upper height is strictly convex in time, as equality
in the convexity inequality would give a common maximizer. This
proves strict volume convexity.

For $L_1$ use the classical formula of Petty \cite[(3.16)]{Petty}
and his discretization argument:
\[
 |\Gamma_1 K|=\frac{2^n}{n!}\E|\det[X_1,\ldots,X_n]|
\]
for independent uniform points. For a finite probability distribution
the support function gives a sum of segments weighted by the masses.
The zonotope volume formula, summing the absolute determinants over
unordered subsets, gives the identity. That formula also follows
by adjoining segments one at a time, as each addition increases
volume by length times perpendicular projection volume. Approximate
the uniform law by finitely supported laws in $K$. Support functions
converge uniformly on the sphere by equicontinuity, and the determinant
expectations converge by compactness. Now apply Theorem~\ref{th:random}
with $C=[0,1]^n$ and the identity test. For $L_\infty$ one has
$\Gamma_\infty K=K$.

\emph{Polar volumes.}
For $n=1$ there is nothing to prove. For $m=n-1>0$ put
\[
 r_t(z)=\|z\cdot Y+W+t\beta(Y)\|_E,\qquad
 I_t=\int_{\R^m} r_t(z)^{-n}\,dz.
\]
The polar volume is $2I_t/n$ by using coordinates $(az,a)$ for
$a>0$ in the upper half of the polar. The Jacobian is $a^m$ and
$a\le1/r_t(z)$. The function $r$ is jointly convex in $(z,t)$ and,
at each fixed $t$, is bounded above and below by positive multiples
of $1+|z|$, by equivalence of norms.

Reparameterize any two different times as $0,1$. Write
$\alpha+\gamma=1$ with both positive. In the following formulas
the subscripts refer to this new time parameter.
Send the density $r_0^{-n}/I_0$ to $r_1^{-n}/I_1$ by the triangular map
$T$ matching successive conditional distribution functions in increasing
order. In detail, match the first marginal quantiles, then match
the next quantiles conditional on each original prefix and its
image, continuing through all $m$ coordinates. The prefix densities
are continuous and strictly positive by the growth bounds and dominated
convergence. With the preceding variables fixed each component is
continuously differentiable in its own variable, onto the line, with
positive derivative equal to the ratio of the conditional densities.
The interpolant $\alpha\,{\rm id}+\gamma T$ is also triangular and
increasing onto the line in each successive variable. Repeated
one-dimensional substitution therefore uses the product of the
diagonal derivatives for either map.

Writing $q=r_1(Tz)/r_0(z)$, the product for $T$ is
$J=(I_1/I_0)q^n$ by telescoping. The product for the interpolant is
at least $(\alpha+\gamma J^{1/m})^m$ by convexity of
$x\mapsto\log(\alpha+\gamma e^x)$. Joint convexity of $r$ gives
\[
 I_\gamma\ \ge\
 \int_{\R^m}r_0(z)^{-n}
 \frac{(\alpha+\gamma J^{1/m})^m}{(\alpha+\gamma q)^n}\,dz
 \ \ge\ \frac{I_0}{\alpha+\gamma I_0/I_1}.
\]
The second step is H\"older's inequality with exponents $n/m$ and $n$,
using $q=(J^{1/m})^{m/n}(I_0/I_1)^{1/n}$. This proves convexity of
$1/I_t$.

For strictness write $t_0\ne t_1$ for the two original times. Equality
in the norm step for a strictly convex norm would require
\[
 z\cdot Y+W+t_0\beta(Y),\qquad z'\cdot Y+W+t_1\beta(Y),
 \qquad z'=Tz,
\]
to be positively proportional almost surely. On the open ball near
zero where the speed vanishes, this forces proportionality factor
one and $z=z'$. The nonzero region then gives a contradiction.

For $L_1$, if $z'\ne z$ the two linear functions on that ball have
opposite signs on an open set. If $z'=z$, choose an interior point
$(y,w)$ with $\beta(y)\ne0$, hence $y\ne0$. There is a nonempty
open slab of $z$ for which $z\cdot y+w$ is strictly between
$-t_0\beta(y)$ and $-t_1\beta(y)$. For each such $z$ opposite signs
persist near $(y,w)$. Thus on the slab, for every partner $z'$, the
triangle inequality is strict. The first integral inequality is
strict as required.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}
\bibitem{CCG}
S.~Campi, A.~Colesanti and P.~Gronchi,
\emph{A note on Sylvester's problem for random polytopes in a convex body},
Rend. Istit. Mat. Univ. Trieste \textbf{31} (1999), 79--94.
\bibitem{CG}
S.~Campi and P.~Gronchi,
\emph{The $L_p$-Busemann--Petty centroid inequality},
Adv. Math. \textbf{167} (2002), 128--141.
\bibitem{CGrev}
S.~Campi and P.~Gronchi,
\emph{On the reverse $L_p$-Busemann--Petty centroid inequality},
Mathematika \textbf{49} (2002), 1--11.
\bibitem{CGpolar}
S.~Campi and P.~Gronchi,
\emph{On volume product inequalities for convex sets},
Proc. Amer. Math. Soc. \textbf{134} (2006), 2393--2402.
\bibitem{FMS}
M.~Fradelizi and F.~Mar\'in Sola,
\emph{Entropy, slicing problem and functional Mahler's conjecture},
\href{https://arxiv.org/abs/2406.07406}{arXiv:2406.07406}
\bibitem{Gardner}
R.~J.~Gardner, \emph{Shadow systems and $L_p$-centroid bodies},
\href{https://arxiv.org/abs/2612.18950}{arXiv:2612.18950}
\bibitem{Lines}
D.~Goel,
\emph{No symmetric convex body with parallel box or ellipsoid sections
centered on a line beats the cube's isotropic constant},
\href{https://doi.org/10.5281/zenodo.25675608}{Zenodo 25675608} (2026).
\bibitem{GMR}
Y.~Gordon, M.~Meyer and S.~Reisner,
\emph{Zonoids with minimal volume-product---a new proof},
Proc. Amer. Math. Soc. \textbf{104} (1988), 273--276.
\bibitem{Kipp}
C.~Kipp, \emph{Isotropic constants and regular polytopes},
Adv. Math. \textbf{476} (2025), article 110361,
\href{https://arxiv.org/abs/2407.01353v2}{arXiv:2407.01353v2}
\bibitem{Meckes}
M.~W.~Meckes, \emph{On symmetric versions of Sylvester's problem},
\href{https://arxiv.org/abs/math/0305411}{arXiv:math/0305411}
\bibitem{MR}
M.~Meyer and S.~Reisner,
\emph{Shadow systems and volumes of polar convex bodies},
\href{https://doi.org/10.1112/S0025579300000061}{Mathematika
\textbf{53} (2006), 129--148}, \href{https://arxiv.org/abs/math/0606305}{arXiv:math/0606305}
\bibitem{PP}
G.~Paouris and P.~Pivovarov, \emph{Randomized isoperimetric inequalities},
\href{https://arxiv.org/abs/1607.00519}{arXiv:1607.00519}
\bibitem{Petty}
C.~M.~Petty, \emph{Centroid surfaces}, Pacific J. Math.
\textbf{11} (1961), 1535--1547.
\bibitem{RB}
J.~Rebollo Bueno, \emph{Stochastic reverse isoperimetric inequalities
in the plane}, \href{https://arxiv.org/abs/2109.01086}{arXiv:2109.01086}
\bibitem{Reisner}
S.~Reisner,
\emph{Zonoids with minimal volume product},
Math. Z. \textbf{192} (1986), 339--346.
\bibitem{RS}
C.~A.~Rogers and G.~C.~Shephard, \emph{Some extremal problems for
convex bodies}, Mathematika \textbf{5} (1958), 93--102.
\end{thebibliography}
\end{document}